\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{lmodern}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\rhog}{\rho_3}
\newcommand{\comparisonconstant}{4}
\title{A Constant-Factor Comparison for 2-Comparable Sets of Triples\\and Color-Avoiding Paths in Three-Colored Tournaments}
\author{Shuma Sato}
\date{Revised December 3, 2026}
\begin{document}
\maketitle
\begin{abstract}
How long a directed path can one guarantee in a three-colored tournament if one may choose a color to avoid? We compare this question with a grid problem. Let $M(a,b,c)$ be the largest size of a set of triples in $[a]\times[b]\times[c]$ in which, for each pair, one triple is strictly larger in at least two coordinates. If paths avoiding color~$i$ have at most $n_i$ vertices, the maximum order of the tournament lies between $M(n_1,n_2,n_3)$ and $\comparisonconstant$ times this number. Writing $\rhog$ for the growth exponent of $M(n,n,n)$, we obtain a color-avoiding path on at least $(m/\comparisonconstant)^{1/\rhog}$ vertices in every three-colored tournament of order $m$, and the exponent is optimal. A rectangular induction gives $\rhog<2$, answering the $[n]^3$ question in Green's Problem~88 and placing the path exponent strictly above $1/2$. The upper bound uses a general digraph theorem that retains at least one quarter of the vertices and assigns intervals within the original simple path bound. The grid theorem, the digraph theorem, and the comparison are formalized in Lean~4.
\end{abstract}
\begin{center}\small\textit{2020 Mathematics Subject Classification.} 05C20, 05D10, 05D05.\end{center}

\section{Introduction}\label{sec:introduction}

A set of triples gives a simple way to keep every color-avoiding path short. Take points in $[n]^3$ such that, for each pair, one point is strictly larger than the other in at least two coordinates. Orient the edge toward that point. Color it by the coordinate that fails to increase, or choose any color if all three increase. A path that avoids color~$i$ now increases strictly in coordinate~$i$ at every step, so it has at most $n$ vertices~\cite[eq.~(3)]{fsw}.

How much larger could a tournament be if we kept the same three path caps but allowed arbitrary edge colors and orientations? Deleting a color may leave a directed cycle, along which no coordinate can increase all the way around. Nevertheless, even with a different cap for each color, the largest tournament has at most a constant times as many vertices as the largest grid construction.

Two triples as above are called \emph{2-comparable}. Write $[n]=\{1,\ldots,n\}$, let $M(r,s,t)$ be the maximum size of a pairwise 2-comparable set in $[r]\times[s]\times[t]$, and put $G(n)=M(n,n,n)$. Each two-coordinate projection is injective, so $G(n)\le n^2$. Gowers and Long~\cite[Problem~1.9]{gowers} asked for the growth rate of $G$. Green asks, \textquotedblleft Is $|S|\le N^{2-\delta}$ for some $\delta>0$?\textquotedblright~\cite[Problem~88]{green}
\begin{theorem}[Grid power saving]\label{thm:power-saving}
There is an absolute $\delta>0$ such that $G(n)\le n^{2-\delta}$ for every $n\ge1$. In particular
\[
\rhog:=\sup_{n\ge2}\frac{\log G(n)}{\log n}<2.
\]
\end{theorem}

For a three-colored tournament $T$, write $D_i$ for the digraph left by deleting color~$i$, and $L_i(T)$ for the largest number of vertices on a simple directed path in $D_i$. Throughout, each path contains at least one vertex. Let $H(n_1,n_2,n_3)$ be the greatest order of a tournament with $L_i(T)\le n_i$ for each $i$, and write $H(n)=H(n,n,n)$.

\begin{theorem}[Constant-factor comparison]\label{thm:comparison}
For all positive integers $n_1,n_2,n_3$,
\begin{equation}\label{eq:rectangular-comparison}
M(n_1,n_2,n_3)\le H(n_1,n_2,n_3)\le\comparisonconstant\,M(n_1,n_2,n_3).
\end{equation}
In particular,
\begin{equation}\label{eq:comparison}
G(n)\le H(n)\le\comparisonconstant\,G(n)
\end{equation}
for every $n\ge1$.
\end{theorem}

The lower bound comes from the grid construction. For the converse, one might give each vertex three coordinates by recording the lengths of the longest paths ending there after each color deletion. As Fox, Sudakov and Wigderson observe, this prescription can fail on an edge $u\to v$ because a longest path to $u$ may already contain $v$~\cite[Sec.~1.2]{fsw}. The upper bound in Theorem~\ref{thm:comparison} recovers a converse at the level of extremal sizes. To see its consequence for paths, let $g(m)$ be the minimum of $\max_i L_i(T)$ over all three-colored tournaments of order~$m$.

\begin{corollary}[Optimal exponent for color-avoiding paths]\label{cor:endpoint}
Every nonempty three-colored tournament $T$ satisfies
\begin{equation}\label{eq:endpoint}
 |T|\le\comparisonconstant\,\bigl(L_1(T)L_2(T)L_3(T)\bigr)^{\rhog/3}.
\end{equation}
For every $m\ge1$, $g(m)\ge(m/\comparisonconstant)^{1/\rhog}$. Also,
\begin{equation}\label{eq:exponents}
\lim_{n\to\infty}\frac{\log G(n)}{\log n}=\rhog,
\qquad
\lim_{m\to\infty}\frac{\log g(m)}{\log m}=\frac{1}{\rhog}.
\end{equation}
In particular, $1/\rhog$ is the largest exponent $b$ for which $g(m)\ge c m^b$ for some $c>0$ and all $m\ge1$. There is an absolute $\varepsilon>0$ such that $g(m)\ge m^{1/2+\varepsilon}$ for every $m\ge1$.
\end{corollary}
The earlier version~\cite{sato-v2} established a fixed power improvement over $\sqrt m$. The comparison reaches the optimal exponent with a uniform constant. Even requiring a directed cycle in every $D_i$ leaves the exponent unchanged (Section~\ref{sec:exponent}).

\paragraph{Two uses of rectangular grids.}
In a 2-comparable set, the majority comparison can go around a cycle, as it does on the three cyclic shifts of $(1,2,3)$. Gowers and Long obtained a power saving when the points admit a single increasing order~\cite[Thm.~1.13]{gowers}. For arbitrary sets, Tiskin proved $G(n)=o(n^2)$ by packing tripods~\cite{tiskin}. To see the correspondence, extend an arm $n-1$ positive unit steps along each axis from each anchor in $[n]^3$. Two tripods meet precisely when each anchor can reach their coordinatewise maximum along at most one axis. Disjointness thus says exactly that the anchors are 2-comparable. Loh's triangle-removal argument~\cite{loh} gives $G(n)\le n^2/\exp(\Omega(\log^* n))$, as observed by Gowers and Long~\cite[Prop.~1.10]{gowers}. For the induction in Section~\ref{sec:grid}, sparsity at a single scale suffices once we know how to pass comparisons to a coarser grid. The device that preserves them is to sample a coordinate value once per interval and share it among all boxes using that interval.

For the tournament comparison we first work with a single digraph. Theorem~\ref{thm:unscaled-intervals} uses a depth-first search to retain at least one quarter of its vertices in blocks with separated intervals. Every interval fits inside the original simple path bound. Section~\ref{sec:embedding} uses these intervals for the first coordinate and the other two path caps for the remaining coordinates. The loss of a factor~$\comparisonconstant$ comes from the retained proportion.

The value of $\rhog$ is still unknown. Section~\ref{sec:upper-construction} gives ten explicit cuboids that improve the five-cuboid construction of Gowers and Long. A larger configuration gives $\rhog>1.558737$ and $1/\rhog<0.64154488533629$. In the modular question following Problem~88, the forbidden differences have exactly one zero coordinate. This allows a whole plane of $p^2$ points, the exact maximum (Appendix~\ref{sec:modular}). The formalization and numerical certificates are described in Appendix~\ref{sec:checks}.

\section{Power saving for comparable triples}\label{sec:grid}
Fixing one coordinate in a 2-comparable set makes the other two a strict chain. We first use this fact to find a scale where the grid is sparse.

\begin{lemma}\label{lem:qualitative}
$G(n)=o(n^2)$.
\end{lemma}
\begin{proof}
Let each triple of a 2-comparable set $S$ give a triangle on three disjoint copies of $[n]$. The two-coordinate projections are injective, so the triangles are edge-disjoint. An extra triangle $(a,b,c)$ would take its edges from $(a',b,c)$, $(a,b',c)$, and $(a,b,c')$ in $S$. Each pair of these triples shares a coordinate, so $a'-a$, $b'-b$, and $c'-c$ would have pairwise opposite signs. Thus there are exactly $|S|\le n^2$ triangles. The triangle removal lemma deletes $o(n^2)$ edges to destroy them all, and their edge-disjointness requires at least $|S|$ deletions~\cite{rs,loh}.
\end{proof}

\subsection{Induction on rectangular grids}\label{sec:induction}

Splitting each axis of $[4]^3$ after 2 sends the comparable points $(1,3,1)$ and $(2,1,3)$ to incomparable box indices $(1,2,1)$ and $(1,1,2)$. We recover comparisons by choosing one representative in each interval and sharing it among the boxes.

Fix a large integer $k\ge4$, to be chosen below, and set $k^{2-3\theta}=2$, so $1/2\le\theta<2/3$. We prove $M(r,s,t)\le2(rst)^\theta$ by induction on $R=rst$. By symmetry take $r\le s\le t$. The case $r\le k$ follows from $M(r,s,t)\le rs$ and $rs/R^\theta\le r^{2-3\theta}\le2$.

Otherwise take a 2-comparable set $S$ in the box and divide each axis into $k$ consecutive intervals as equally as possible. Let $a_i$ be the maximum interval length on axis $i$ and $V=a_1a_2a_3$. For each occupied box $e$ let $S_e=S\cap e$. Write $u_i(e)=|\pi_i(S_e)|/a_i$ for its normalized projection size on axis $i$, and put
\[
 p_e=\prod_{i=1}^3u_i(e),\qquad m_e=\frac{|S_e|}{2V^\theta}.
\]
Each box is smaller than the parent, and ranking the used values preserves comparisons. Thus induction yields $m_e\le p_e^\theta$. As $2\theta\ge1$, we have $m_e^2\le p_e\le1$.

Each fixed coordinate value on axis $i$ meets at most $2k-1$ occupied boxes, since the other two box indices form a weakly increasing chain. Counting these visits and dividing by $a_i$ gives $\sum_e u_i(e)\le2k^2$. By the arithmetic--geometric mean inequality,
\[
 \sum_e m_e^{2/3}\le\sum_e p_e^{1/3}
 \le \tfrac13\sum_{i,e}u_i(e)\le 2k^2.
\]

On an axis-parallel line of box indices, order the masses as $m_{(1)}\ge m_{(2)}\ge\cdots$. In the first $j$ boxes, only the varying axis can use more than one interval. The product of the occupied coordinate counts is therefore at most $jV$ and strictly below $R$. Induction gives $j m_{(j)}\le j^\theta$. Consequently the sum of $m_e^4$ on any line is at most $\sum_{j\ge1}j^{-4/3}\le4$.

Choose a uniform representative from each interval, independently. Mark a box if each projection contains its representative. Every interval on axis $i$ has length at most $a_i$, so a box is marked with probability at least $p_e\ge m_e^2$. If two marked boxes share just one index, each contains a point with the common representative on that axis. Comparing those points makes the other two indices strictly increase in the same direction. With no shared index, two of the three comparisons always agree in direction.

Choose a maximal family of marked boxes with no two on one axis-parallel line. Its indices are 2-comparable, so at most $G(k)$ boxes are selected. By maximality every mark lies on one of the three lines through a selected box. Hence $\sum_{\text{marked }e}m_e^4\le12G(k)$, and taking expectations gives $\sum_e m_e^6\le12G(k)$. H\"older's inequality between the two moment bounds gives
\[
 \sum_e m_e\le
 \left(\sum_e m_e^{2/3}\right)^{15/16}
 \left(\sum_e m_e^6\right)^{1/16}
 \le (2k^2)^{15/16}(12G(k))^{1/16}.
\]
By Lemma~\ref{lem:qualitative} the last bound is at most $k^2/8$ for a sufficiently large fixed $k$. Now $V\le 8R/k^3$, $8^\theta\le4$, and $k^{2-3\theta}=2$, so $|S|=2V^\theta\sum_e m_e\le 2R^\theta$, closing the induction.

\subsection{Lexicographic products}\label{sec:tensor}

Take words of length $\ell$ over a 2-comparable set, ordering each coordinate word lexicographically~\cite[Lemma~1.7 and the discussion after Proposition~1.10]{gowers}. The first differing letter of two words supplies two strict comparisons in the product. Hence $M(r,s,t)^\ell\le M(r^\ell,s^\ell,t^\ell)\le 2(rst)^{\ell\theta}$. Taking $\ell$th roots and letting $\ell$ tend to infinity gives
\begin{equation}\label{eq:rectangle}
 M(r,s,t)\le (rst)^\theta,\qquad \theta=(2-\delta)/3,\quad \delta>0.
\end{equation}
Setting $r=s=t=N$ gives Theorem~\ref{thm:power-saving}.

\section{Intervals in a finite digraph}\label{sec:intervals}

The intervals encode how far a walk may progress between blocks. The budget for all the intervals is the length bound for \emph{simple} paths in the original graph. To use that budget, we will construct a simple path to every possible exit of a block.

\begin{theorem}[Intervals within the path bound]\label{thm:unscaled-intervals}
Let $D$ be a finite digraph on $m$ vertices. Suppose that every simple directed path in $D$ has at most $L$ vertices. There is a set $W$ of at least $\lceil m/4\rceil$ vertices, partitioned into blocks $B$, with integer intervals $J_B\subseteq[L]$ of size at least $|B|$. For every arc of $D[W]$ from a block $B$ to a different block $B'$, we have $\max J_B<\min J_{B'}$.
\end{theorem}

\begin{proof}
Let $H$ be the set of unprocessed vertices. For $v\in H$, let $a_H(v)$ be the maximum length, in vertices, of a simple directed path in $D$ ending at $v$ and meeting $H$ only at $v$. The singleton path gives $a_H(v)\ge1$, and $a_H(v)$ can only increase as $H$ shrinks while retaining $v$.

In $D[H]$, choose a strongly connected component $C$ with no incoming arc from any other component. In $C$ choose a root $r$ maximizing $a_H$, put $t=a_H(r)$, and run a depth-first search from $r$ within $C$. Write $x_1,\dots,x_s$ for the vertices of $C$ in reverse discovery order and $d_j$ for the number of vertices on the search-tree path from $r$ to $x_j$. A new discovery increases the search depth by at most one, so $d_{j-1}\le d_j+1$ for $2\le j\le s$.

Let $k$ be the least index satisfying $d_k-1\le k$. Such an index exists because $x_s=r$. Just before the discovery of $x_k$, the unseen set is $U=\{x_1,\ldots,x_k\}$ and the active stack $P$ has $d_k-1\le k$ vertices. All other vertices of $C$ have finished the search. They have no arc to $U$. Each search-tree path to $U$ follows an initial segment of $P$ and then stays in $U$, since a finished vertex has no unseen descendant.

For $j<k$, minimality of $k$ gives $d_j-1>j$. For $k>1$, $d_k\ge d_{k-1}-1>k-1$, and $d_1\ge1$ handles $k=1$. Thus $d_j\ge j$ for all $j\le k$. Keep the block
\[
 B=\{x_{\lfloor k/2\rfloor+1},\ldots,x_k\},\qquad b=|B|=\lceil k/2\rceil,
\]
so $B$ consists of the next $b$ discoveries, whose tree paths each have at least $b$ vertices. Processing $P$ together with $U$ puts every such path inside the batch. We keep only $B$, which is at least one quarter of the batch since $|P\cup U|\le2k\le4b$.

A path attaining $t$ and a search-tree path to $y\in B$ meet only at the root. Their concatenation is therefore simple and has at least $t+b-1$ vertices, so $t+b-1\le L$. Assign the block the $b$-point interval $J_B=[t,t+b-1]\cap\mathbb Z$.

Set $H'=H\setminus(P\cup U)$. There is no arc from $H'$ to $B$ by the choice of $C$ and the search property of finished vertices. For an arc $y\to v$ from $B$ to $H'$, appending $v$ to the concatenated path gives a simple path with at least $t+b$ vertices that meets $H'$ only at $v$. Hence $a_{H'}(v)\ge t+b$. If $v$ is later retained in a block $B'$, the value at the root of its component is at least this large, so $\min J_{B'}\ge t+b>\max J_B$. This proves the required separation for every arc between blocks. Repeating the procedure processes disjoint batches and keeps at least one quarter of the vertices in total.
\end{proof}

A directed walk in $D[W]$ visits at most $L$ distinct vertices. Each move to a new block advances strictly to a later interval, so the walk visits at most the sum of the lengths of a disjoint family of intervals in $[L]$.

\paragraph{Higher retention.}
The same search gives retention $3/4$ with all intervals in $[42L]$. Choose the first $k$ with $7(d_k-1)\le k$, set $q=\lfloor k/7\rfloor$, and keep $x_{q+1},\ldots,x_k$. The stack and the discarded part of $U$ together have at most $2q$ vertices, and at least $6q$ are kept. Minimality and the one-step depth bound give $7d_j\ge j$ for $j\le k$. For each kept $x_j$ we have $b=k-q\le 6(q+1)\le 6j\le42d_j$. Thus each exit has a search-tree path of length at least $h=\lceil b/42\rceil$. Use the same entry-path argument with $h$ in place of $b$, and replace each position of $[t,t+h-1]$ by $42$ consecutive integer positions. The resulting interval has size at least $b$ and preserves every required strict separation.

\section{From ordered intervals to a grid}\label{sec:embedding}

Write $L_i=L_i(T)$. Suppose a block of vertices comes with a choice of first coordinates in an interval. Two blocks with overlapping intervals may give some vertices the very same first coordinate. Those vertices must therefore be strictly ordered in \emph{both} remaining coordinates. We construct these coordinates as heights in acyclic subgraphs of $D_2$ and $D_3$.

A height in an acyclic digraph $A$ is the length $h(v)$ of a longest path ending at $v$. It increases along every edge of $A$. Suppose $A$ is an inclusion-maximal acyclic spanning subgraph of a digraph $D$. Any omitted edge $u\to v$ would close a directed cycle if added, so $A$ already contains a path from $v$ to $u$ and $h(v)<h(u)$. Thus the height distinguishes the ends of \emph{every} edge of $D$ and takes values at most the longest path length in $D$. We can prescribe any acyclic set of edges before extending it to such an $A$.

The first coordinate orders any two blocks whose intervals are disjoint. For overlapping intervals we can use edges of color~1, which survive in both $D_2$ and $D_3$. The intervals and a chosen total order within each block define a strict partial order $P$. Reachability along the chosen edges gives a second order $Q$. Even though those edges individually join $P$-incomparable pairs, a path of them might reverse a $P$-comparison. The next lemma explains why giving that path priority still leaves a consistent order for constructing both heights.

\begin{lemma}[Merging two orders]\label{lem:order}
Let $P$ be a strict partial order on a finite set and let $F$ be an acyclic digraph on that set whose edges join only $P$-incomparable pairs. Let $Q$ be reachability by a positive-length path in $F$. Suppose every $P$-incomparable pair is $Q$-comparable. Orient each $Q$-comparable pair according to $Q$ and every remaining pair according to $P$. The resulting orientation is a strict total order.
\end{lemma}
\begin{proof}
It suffices to rule out a directed triangle. Two consecutive $Q$-edges would orient the third pair by transitivity, and three edges ordered by $P$ cannot form a cycle either. The remaining possibility has $x<_P y<_P z$ and an $F$-path from $z$ back to $x$, with neither $x$ nor $z$ comparable to $y$ in $Q$. Let $w$ be the first vertex on that path which is no longer strictly above $y$ in $P$. Its predecessor is above $y$, so an edge from it to $y$ or to a vertex below $y$ would join $P$-comparable vertices. Thus $w$ lies strictly inside the path and is incomparable with $y$ in $P$. By hypothesis $w<_Q y$ or $y<_Q w$. In the first case the path from $z$ to $w$ gives $z<_Q y$, and in the second the path from $w$ to $x$ gives $y<_Q x$. Either contradicts the choice of triangle.
\end{proof}

Across disjoint intervals the first coordinate already supplies one strict comparison. Where intervals overlap, common reachability must supply both comparisons in the two heights. We retain the freedom to choose first coordinates within each interval so that, at the end, we can also separate the vertices of a single block.

\begin{lemma}[Embedding from intervals]\label{lem:embed}
Partition a nonempty set $W\subseteq V(T)$ into blocks $B$. Assign each block a nonempty integer interval $J_B\subseteq[r]$. Whenever an edge of $D_1[W]$ goes from $B$ to a different block $B'$, assume $\max J_B<\min J_{B'}$. Set $\ell_i=L_i(T[W])$ for $i=2,3$. There are sets $\Pi_B\subseteq[\ell_2]\times[\ell_3]$ of size $|B|$ such that every point of $J_B\times \Pi_B$ is 2-comparable to every point of $J_{B'}\times \Pi_{B'}$ for distinct blocks $B,B'$. If $|J_B|\ge |B|$ for all $B$, then
\[
 |W|\le M\bigl(r,L_2(T[W]),L_3(T[W])\bigr).
\]
\end{lemma}
\begin{proof}
Define $P$ on the vertices by choosing an arbitrary total order within each block. Between two blocks, put every vertex of the first before every vertex of the second if the first interval lies strictly to the left of the second. Overlapping intervals give incomparable vertices. This is a strict partial order.

\emph{Overlapping intervals.} All edges between $P$-incomparable vertices have color~1, so we may prescribe the same ones in $D_2$ and $D_3$. Take an inclusion-maximal acyclic spanning subgraph $F_0$ of these edges and let $Q$ be its reachability order. For an omitted edge, a path from its head back to its tail must already lie in $F_0$. Every $P$-incomparable pair is thus $Q$-comparable, and Lemma~\ref{lem:order} gives a common total order $\prec$. Including $F_0$ in both height graphs ensures that both heights increase along every $Q$-comparison.

\emph{Separated intervals.} Consider a pair in distinct blocks that $Q$ leaves incomparable. The intervals are disjoint. We can now say exactly what else to prescribe.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
Edge color & What the first coordinate gives & Edge to prescribe\\
\midrule
1 & Distinct values & None\\
2 & Increase along the edge & Keep it in $D_3$\\
3 & Increase along the edge & Keep it in $D_2$\\
\bottomrule
\end{tabular}
\end{center}
In the last two rows the edge survives in $D_1$, so the interval hypothesis gives the increase in the middle column. These prescribed edges follow $P$ and hence $\prec$. The common edges of $F_0$ also follow $\prec$. We may therefore extend the prescription separately in each of $D_2[W]$ and $D_3[W]$ to a maximal acyclic spanning subgraph. Let $h_2,h_3$ be their heights.

The pair $(h_2,h_3)$ distinguishes any two vertices, since their edge survives in at least one of the two deletions. Write $\Pi_B$ for the set of height pairs in block $B$. Across blocks, a $Q$-comparable pair increases in both heights. For the remaining pairs, the table checks the conclusion for \emph{every} choice of first coordinates from the intervals: in the last two rows the prescribed height increases with the first coordinate, and in the first row both heights differ. In that row all three comparisons are strict, so two agree in direction.

If $|J_B|\ge|B|$, assign distinct integers from $J_B$ to the vertices in $B$ in increasing order of $h_2+h_3$, breaking ties arbitrarily. Within a block, a pair agreeing in one height is ordered in the same direction in its first coordinate and its other height. A pair differing in all three coordinates has two strict comparisons that agree. The resulting triples form the required 2-comparable set.
\end{proof}

When $D_1$ is acyclic, give each vertex its own block and the singleton interval at its $D_1$-height. Lemma~\ref{lem:embed} then gives $|T|\le M(L_1,L_2,L_3)$. Since the grid construction makes all three deletions acyclic, the maximum order for caps $n_1,n_2,n_3$ is exactly $M(n_1,n_2,n_3)$ if at least one deletion is acyclic. Theorem~\ref{thm:unscaled-intervals} supplies intervals for arbitrary color deletions.

\section{The finite comparison}\label{sec:comparison}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
A largest 2-comparable grid set produces a tournament with the prescribed caps by the construction in the introduction. For the upper bound let $T$ be any tournament satisfying the caps and apply Theorem~\ref{thm:unscaled-intervals} to $D_1$ with $L=n_1$. It keeps a set $W$ of at least $|T|/4$ vertices with intervals in $[n_1]$. On $T[W]$ the other two path caps still hold. Lemma~\ref{lem:embed} gives
\[
 |T|/4\le |W|\le M(n_1,n_2,n_3).
\]
This bounds the maximum order under the three caps and gives the stated comparison.
\end{proof}

\section{The reciprocal exponent}\label{sec:exponent}

The functions $H$ and $g$ record the same threshold from opposite sides:
\begin{equation}\label{eq:threshold}
 g(m)\le n\quad\Longleftrightarrow\quad m\le H(n).
\end{equation}
Indeed, taking an induced subtournament can only shorten its paths. Thus the finite comparison already explains why the two exponents should be reciprocal. To obtain the rectangular bound and the constant at the endpoint, we first turn an arbitrary box into a cube.

\begin{proof}[Proof of Corollary~\ref{cor:endpoint}]
A 2-comparable set in $[a]\times[b]\times[c]$, together with its two cyclic permutations, has a threefold lexicographic product in $[abc]^3$. As in Section~\ref{sec:tensor}, the first factor where two product points differ gives two strict comparisons. Hence
\begin{equation}\label{eq:rectangular-power}
 M(a,b,c)^3\le G(abc)\le (abc)^{\rhog}.
\end{equation}
The last inequality holds by definition of $\rhog$ and also holds at $abc=1$. Theorem~\ref{thm:comparison} now gives~\eqref{eq:endpoint}. With $L=\max_i L_i(T)$, we obtain $m\le\comparisonconstant\,L^{\rhog}$, which proves the claimed lower bound on $g(m)$.

Lexicographic products give $G(ab)\ge G(a)G(b)$. Thus any fixed box of side $q\ge2$ supplies a lower bound at every larger scale. The $r$th power of an extremal set fits in $[n]^3$ for $r=\lfloor\log n/\log q\rfloor$, so $G(q)^r\le G(n)\le n^{\rhog}$. As $n\to\infty$, the lower bound gives a limit inferior of at least $\log G(q)/\log q$ for $\log G(n)/\log n$. Taking the supremum over $q$ gives the first limit in~\eqref{eq:exponents}, and~\eqref{eq:comparison} gives the same limit for $\log H(n)/\log n$.

To pass from $H$ to $g$, take $k=g(m)$. The threshold~\eqref{eq:threshold} gives $H(k-1)<m\le H(k)$ as soon as $k\ge2$, and finiteness of each $H(k)$ forces $k\to\infty$ with $m$. On dividing the logarithms by $\log k$, the lower and upper bounds tend to the same value $\rhog$, since $\log(k-1)/\log k\to1$. We may take reciprocals because the diagonal triples give $G(n)\ge n$ and hence $\rhog\ge1$. This proves the second limit in~\eqref{eq:exponents}, which in turn forces $b\le1/\rhog$ in any uniform lower bound $g(m)\ge c m^b$.

For the coefficient-one bound we need a strict inequality at small orders. We claim that $m<L^2$ whenever $m>1$. Take the height levels of an inclusion-maximal acyclic spanning subgraph of $D_1$. Every edge of $D_1$ joins distinct levels by the height argument in Section~\ref{sec:embedding}, so all edges within a level have color~1. Each level therefore contains a directed Hamilton path, obtained by inserting its vertices successively into a path. These disjoint paths survive in both $D_2$ and $D_3$. Extend their union in each deletion to a maximal acyclic spanning subgraph. The two resulting height functions give an injection into $[L]^2$, because every pair has an edge in at least one deletion. Each level maps to a chain strictly increasing in both coordinates, and there are at most $L$ such chains. If $m=L^2$, they must cover the entire square. But upon reaching its last row or last column a chain has one coordinate equal to $L$ and can go no farther. Thus $L$ chains cover at most $L$ of those $2L-1$ boundary points, an impossibility for $L\ge2$, as holds when $m>1$.

By Theorem~\ref{thm:power-saving}, $1/\rhog>1/2$. The limit in~\eqref{eq:exponents} gives $g(m)\ge m^{1/2+\varepsilon_0}$ at all sufficiently large orders for some $\varepsilon_0>0$. The strict inequality $g(m)>\sqrt m$ on the remaining finite range $m>1$ allows one positive $\varepsilon\le\varepsilon_0$ for that range as well. For $m=1$ both sides are one.
\end{proof}

\paragraph{When every deletion contains a cycle.} The optimal exponent persists even under this restriction. Let $g_{\mathrm{cyc}}(m)$ be the minimum restricted to these tournaments. To an extremizer on $m-6$ vertices append two directed triangles, one entirely of color~1 and one entirely of color~2. Direct every edge between an old and a new vertex toward the new one. Orient the edges between the two triangles arbitrarily and color all remaining edges arbitrarily. Every deletion leaves at least one triangle. A path uses its old vertices in a single initial segment, so for $m\ge7$,
\[
 g(m)\le g_{\mathrm{cyc}}(m)\le g(m-6)+6.
\]
The limit in~\eqref{eq:exponents} applies to both bounds. The lower bounds in Corollary~\ref{cor:endpoint} also apply to $g_{\mathrm{cyc}}$ on its domain.

\section{How large can the grid exponent be?}\label{sec:upper-construction}

The comparison gives a second use for any lower bound on $\rhog$: it limits the path exponent in every three-colored tournament theorem. Hamaker and Stein's tripod packing~\cite{hs} already gives $g(m)=O(m^{0.663})$~\cite[Sec.~1.1]{fsw}. Gowers and Long obtained a grid exponent of about $1.546$ from five cuboids and suggested that their construction might be optimal~\cite[Thm.~1.14 and Sec.~3.3]{gowers}. Here is a configuration whose improvement can be checked by hand.

To extract a grid exponent from geometry, take open cuboids of volumes $v_B$ in the unit cube, every pair separated in the same direction on at least two axes. Their boundaries may touch. Replace each cuboid by a scaled copy of the configuration. Two descendants separate on two axes at the first choice where they differ, while their volumes multiply at each step. After $j$ steps the sum of the $a$th powers of the volumes is therefore $(\sum_B v_B^a)^j$. The exponent $a_*$ at which this sum stays equal to one is the one that survives iteration. The discretization lemma of Gowers and Long~\cite[Lemma~3.3]{gowers} turns this into $G(n)\ge n^{3a_*-\eta}$ for some $n\ge2$ for each $\eta>0$. It is consequently enough to exhibit $\sum_B v_B^a>1$ to conclude that $\rhog\ge3a_*>3a$.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.40\linewidth}\centering
\setlength{\unitlength}{9pt}
\newcommand{\footbox}[5]{\put(#1,#2){\framebox(#3,#4){\scriptsize $#5$}}}
\newcommand{\xtick}[1]{\put(#1,0){\line(0,-1){.3}}\put(#1,-.55){\makebox(0,0)[t]{\scriptsize $#1$}}}
\newcommand{\ytick}[1]{\put(0,#1){\line(-1,0){.3}}\put(-.55,#1){\makebox(0,0)[r]{\scriptsize $#1$}}}
\begin{picture}(17,16)(-1.8,-1.5)
\thinlines
\put(0,0){\framebox(13,13){}}
\footbox{0}{0}{5}{4}{1}
\footbox{0}{4}{5}{3}{3}
\footbox{0}{7}{5}{1}{5}
\footbox{5}{8}{1}{5}{1}
\footbox{6}{8}{3}{5}{3}
\footbox{9}{8}{4}{5}{5}
\footbox{6}{0}{3}{3}{2}
\footbox{9}{0}{1}{3}{4}
\footbox{10}{3}{3}{1}{2}
\footbox{10}{4}{3}{3}{4}
\xtick{0}\xtick{5}\xtick{6}\xtick{9}\xtick{10}\xtick{13}
\ytick{3}\ytick{4}\ytick{7}\ytick{8}\ytick{13}
\put(14,0){\makebox(0,0){\small $x$}}
\put(0,14){\makebox(0,0){\small $y$}}
\end{picture}
\end{minipage}\hspace{1em}
\begin{minipage}[c]{.29\linewidth}\centering
\small
\begin{tabular}{@{}cc@{}}
\toprule
Label & $z$-interval\\
\midrule
1 & $(0,2)$\\
2 & $(2,3)$\\
3 & $(3,6)$\\
4 & $(6,7)$\\
5 & $(7,9)$\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Each numbered rectangle is the $xy$-projection of an open cuboid. Its label specifies the $z$-interval. The ten cuboids occur in pairs under $(x,y,z)\mapsto(13-y,13-x,9-z)$.}
\label{fig:ten-boxes}
\end{figure}

\paragraph{A ten-cuboid construction.}
Figure~\ref{fig:ten-boxes} gives ten cuboids in a $13\times13\times9$ box. On every horizontal or vertical line through the rectangle interiors, the labels increase with the varying coordinate. The two rectangles of each label are strictly ordered on both axes. This checks 2-comparability, since any pair separated on all three axes has two separations in the same direction. After rescaling to the unit cube the volumes are $j/1521$ for $j=40,45,10,9,3$, each occurring twice. In this order put
\[
 (b_j)=(152626,162203,74570,70619,40032).
\]
The integer comparisons $b_j^{60}\,1521^{31}\le10^{360}j^{31}$ give $10^6(j/1521)^{31/60}\ge b_j$. Summing over both cuboids of each volume gives a volume sum of at least $2\sum_j b_j/10^6=1.0001$ at $a=31/60$, and hence $\rhog>31/20$. At the same test exponent the entire symmetric five-cuboid family has volume sum below one (Appendix~\ref{sec:checks}).

The same volume test on 43 and 1,882 cuboids gives successively stronger bounds (Appendix~\ref{sec:checks}). For the common exponent the resulting range is
\[
  1.558737<\rhog<2,\qquad
  \tfrac12<1/\rhog<0.64154488533629 .
\]
The exact value of $\rhog$ remains open. Determining it would settle both the growth exponent for comparable triples and the optimal exponent for a color-avoiding path. The exponent leaves open how much cycles can increase the maximum order at a fixed scale. What is the least $C\in[1,\comparisonconstant]$ for which $H(n)\le C G(n)$ for every $n$? In particular, is $H(n)=G(n)$ for every $n$?

\appendix
\section{Two variants of the grid question}\label{sec:modular}

There are two ways to change the comparison condition. Allowing two coordinates to tie can leave a whole plane, and controlling occupancy along a line restores a power saving. Requiring agreement on more coordinates leads back to triples by projection.

\subsection{Green's modular question}

Let $p$ be a positive odd integer. Put $I_p=\{1,\ldots,(p-1)/2\}\subset \mathbb Z/p\mathbb Z$, and let $D_p$ consist of all coordinate permutations of $(0,u,-v)$ with $u,v\in I_p$. For odd primes $p$, this is the forbidden difference set in Green's comment to Problem 88 \cite{green}. Call $A\subseteq (\mathbb Z/p\mathbb Z)^3$ admissible if $(A-A)\cap D_p=\varnothing$.

\begin{theorem}\label{thm:modular}
For every positive odd integer $p$, the maximum size of $A\subseteq(\mathbb Z/p\mathbb Z)^3$ with $(A-A)\cap D_p=\varnothing$ is $p^2$.
\end{theorem}

\begin{proof}
The plane $\{(x,y,x):x,y\in\mathbb Z/p\mathbb Z\}$ has size $p^2$. Any of its differences has the form $(d,e,d)$. If exactly one entry vanishes, the nonzero entries coincide, so they cannot lie in the disjoint sets $I_p$ and $-I_p$.

For the upper bound, consider the map $(x,y,z)\mapsto(x,y+z)$. If distinct points of $A$ have the same image, their difference is $(0,d,-d)$ for some $d\ne0$. Since $I_p$ and $-I_p$ partition the nonzero residues, this difference belongs to $D_p$. The map is therefore injective on $A$ and has a codomain of size $p^2$.
\end{proof}

Each element of $D_p$ has exactly one zero coordinate. In particular, the condition allows all nonzero axis-parallel differences. This permits a plane of $p^2$ points for every odd prime and rules out a power saving in Green's modular question.

\subsection{What changes when ties on two axes are allowed?}\label{sec:line-occupancy}

Call a set in $[N]^3$ \emph{weakly admissible} if it contains no two points with one coordinate equal and the other two differences nonzero and of opposite signs. If $W(N)$ is the maximum size of such a set, then
\begin{equation}\label{eq:weak}
N^2\le W(N)\le N^2+\left\lfloor\frac{N-1}{3}\right\rfloor.
\end{equation}
Furthermore, a weakly admissible set with at most $d\ge1$ points on each axis-parallel line has size at most $d\,G(N)$.

To see this, connect consecutive points on every axis-parallel line by directed edges in the increasing direction. Each vertex has outdegree and indegree at most one. For example, the ends of two outgoing edges in different directions would form a forbidden pair. The coordinate sum increases along edges, so the graph is a disjoint union of directed paths, including isolated vertices. Cyclically coloring each path in order with $d$ colors gives the line-occupancy bound. The points of any one line occur consecutively along its path, so no two points of one color agree in two coordinates. Pairs in one color with one equal coordinate are 2-comparable by the weak condition, and the other pairs are 2-comparable by majority.

For \eqref{eq:weak}, the lower bound is given by $\{(x,y,x):x,y\in[N]\}$. For the upper bound let $m$ be the size of the set, $c$ the number of directed paths, and $P$ the sum of the sizes of the three two-coordinate projections. Counting the directed edges by lines and by paths gives $3m-P=m-c$, so $P=2m+c$. Each path has at most $3N-2$ vertices, which gives $c\ge m/(3N-2)$.

Build a tripartite graph on three copies of $[N]$ with the projections as its edges. Its triangles are exactly the triples of the set. Indeed, a triangle outside the set would require three supplying points, one for each edge. These points differ from the candidate triple in three different coordinates, with nonzero changes $d_1,d_2,d_3$. Comparing the supplying points in pairs, the weak condition would require the three changes to have pairwise opposite signs, an impossibility. Each absent triangle contains a missing edge, and each missing edge occurs in $N$ candidate triples. Hence $N^3-m\le N(3N^2-2m-c)$. Substitution gives
\[
m\le \frac{N^3(3N-2)}{3N^2-3N+1}<N^2+\frac N3,
\]
which gives \eqref{eq:weak} since $m$ is an integer.

For odd $p\ge3$, partition each residue axis into two consecutive intervals of length at most $h=(p+1)/2$. In each of the resulting eight boxes, the signs of the nonzero integer differences agree with the modular halves $I_p$ and $-I_p$. Thus a modularly admissible set with at most $d$ points per axis-parallel line has size at most $8d G(h)\le 8d h^{2-\delta}$. In particular, the power saving holds if nonzero axis-parallel differences are forbidden as well.

\subsection{Higher-dimensional grids}\label{sec:higher}

Write $G_{q,r}(N)$ for the maximum size of a subset of $[N]^q$ in which any two distinct points have at least $r$ strict coordinate comparisons in one common direction.

\begin{proposition}\label{prop:higher}
For $2\le r<q$ the same $\delta$ as in Theorem~\ref{thm:power-saving} satisfies
\[
G_{q,r}(N)\le N^{q-r-1}G(N)\le N^{q-r+1-\delta}.
\]
\end{proposition}

\begin{proof}
Fix the values of $q-r-1$ coordinates. In any pair from this fiber, at least $r$ of the $r+1$ remaining coordinates compare strictly in the same direction. Projection onto any three of the remaining coordinates therefore preserves at least two such comparisons. The projection is injective and its image is 2-comparable, so the fiber contains at most $G(N)$ points. There are at most $N^{q-r-1}$ fibers.
\end{proof}

Fox, Sudakov, and Wigderson discuss power savings for these parameters \cite[Section 1.2]{fsw}. For $r\ge3$, their Proposition 1.5 makes the $(r+1,r)$ comparable-set problem equivalent to the increasing-sequence problem since $r>2(r+1)/3$. The same projection on three coordinates then permits the use of Gowers and Long's bound for 2-increasing sequences \cite[Theorem 1.13]{gowers}. Thus a fixed power saving for $r\ge3$ already follows from the earlier results. For $r=2$, the bound in every dimension $q\ge3$ is a direct consequence of Theorem~\ref{thm:power-saving}, by fixing $q-3$ coordinates.

The correspondence with aligned $(q,r)$-pod packings \cite[Section 1.2]{fsw} transfers this bound to a packing density of $O_{q,r}(N^{-\delta})$ for pods of side length $N$. Indeed, one pod consists of the vectors in $\{0,\ldots,N-1\}^q$ with at most $r-1$ positive coordinates, and has $O_{q,r}(N^{r-1})$ points. Two translations with anchors in the same $N$-box are disjoint exactly when the anchors are $r$-comparable. This follows by testing the coordinatewise maximum of the two anchors. Partitioning the anchor lattice into $N$-boxes and applying Proposition~\ref{prop:higher} gives the claimed density. For $q=3,r=2$ this is the tripod bound. The same three-dimensional grid bound applies to the monotone partial matrices of \cite[Section 4.3]{aronov} by sending each filled cell to its column, row, and label.

\section{Certificates and formal verification}\label{sec:checks}
\subsection{Cuboid volume certificates}
\paragraph{The five-cuboid comparison.}
The symmetric family of Gowers and Long~\cite[Sec.~3.3]{gowers} has two volumes $x^3$ and three volumes $x^2(1-2x)$, where $0<x<1/2$. Set $a=31/60$ and $y=(1-2x)/x$. The volume sum is $F(y)=(2+3y^a)/(2+y)^{3a}$. Its derivative has the sign of $1-y-y^{1-a}$, so $F$ attains its maximum at the unique $u$ with $1-u=u^{29/60}$. At this point $F(u)^{-60}=u^{29}(2+u)^{33}$. Now $3^{29}\cdot8^{31}<5^{60}$ gives $u>3/8$, and $3^{29}\cdot19^{33}>8^{62}$ gives $F(u)^{-60}>1$. Thus the five cuboids have volume sum below one at $31/60$ for every $x$.

\paragraph{Certificates for 43 and 1,882 cuboids.}
Placing a scaled copy of the 43-cuboid configuration inside each of its cuboids gives $43^2$ cuboids. Opening gaps along coordinate axes permits 33 more. A new cuboid of width $h$ and two fixed side lengths contributes a term of order $h^a$ to the volume sum, while rescaling the old cuboids changes their contribution by $O(h)$. For $0<a<1$ this favors thin insertions. The certificates use only the final coordinates. In each data file the integer widths on every axis sum to a common denominator. Their normalized cumulative sums are the boundary coordinates, starting at zero. Two cuboids are separated on an axis when the right boundary index of one is at most the left boundary index of the other.

In the table $\alpha=t/2^{52}$, $Q=10^{30}$, and $S$ is a computed integer lower bound on $Q\sum_B v_B^\alpha$. The last column is a strict upper bound on $1/(3\alpha)$. The second family yields the interval for $\rhog$ and its reciprocal in Section~\ref{sec:upper-construction}.
\begin{center}
\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
Boxes & Pairs tested & $t$ & $S-Q$ & Upper bound\\
\midrule
43 & 903 & 2339759678344877 & 762747722778255 & 0.64160430222138\\
1882 & 1,770,021 & 2339976375937056 & 314470698739419 & 0.64154488533629\\
\bottomrule
\end{tabular}
\end{center}

\begin{samepage}
For each volume $v$, put $r_0=\lfloor Qv\rfloor$ and $r_j=\lfloor\sqrt{Qr_{j-1}}\rfloor$ for $1\le j\le52$. Then $r_j/Q\le v^{1/2^j}$. Start with $b=Q$ and replace $b$ by $\lfloor br_j/Q\rfloor$ for each nonzero binary digit of $\alpha$ in position $j$ after the point. Summing the final values of $b$ gives $S$. Both entries have $S>Q$, so $a_*>\alpha$. The coordinate files and integer checker are available with the \href{https://github.com/aomussi/ai-math-open-problems/blob/02db3288e83621d691d70b6f5a240c89ccc21bd1/results/green-problem-88/certificate/README.md}{verification instructions}.
\par\end{samepage}

\subsection{Lean 4 verification}\label{sec:verification}

The \href{https://github.com/aomussi/ai-math-open-problems/blob/02db3288e83621d691d70b6f5a240c89ccc21bd1/results/green-problem-88/lean/README.md\#verification}{Lean sources and verification instructions} pin Lean~4.35.0 and Mathlib~v4.35.0. The interval theorem is in \texttt{Green88.DirectedPath}. Its zero-based, half-open intervals give the convention of Theorem~\ref{thm:unscaled-intervals} after shifting the coordinate values by one. The comparison and path declarations are in \texttt{Green88.ColoredTournament}.

\begin{center}\small
\begin{tabular}{@{}p{0.45\linewidth}l@{}}
\toprule
Statement & Lean declaration\\
\midrule
Grid power saving in Green's Problem~88 & \texttt{Green88.green\_88}\\
Quarter retention with intervals in $[L]$ & \texttt{retain\_unscaled\_intervals}\\
$M(n_1,n_2,n_3)\le H(n_1,n_2,n_3)\le\comparisonconstant\,M(n_1,n_2,n_3)$ & \texttt{rectangular\_constant\_comparison\_four}\\
$G(n)\le H(n)\le4G(n)$ & \texttt{finite\_size\_constant\_comparison\_four}\\
$|T|\le4(L_1 L_2 L_3)^{\rhog/3}$ & \texttt{rectangular\_path\_endpoint\_four}\\
$g(m)\ge(m/4)^{1/\rhog}$ & \texttt{path\_lower\_bound\_four}\\
Reciprocal exponents~\eqref{eq:exponents} & \texttt{reciprocal\_exponents}\\
\bottomrule
\end{tabular}\end{center}

The grid theorem follows the two-moment proof in Section~\ref{sec:grid}. It uses finite double counting for the sampling step and Mathlib's triangle removal lemma for the qualitative bound. The project also contains the modular and higher-dimensional theorems. A separate Palomar replay checked six earlier theorems with three proof checkers.

\begin{samepage}
From the linked Lean project directory run
\begin{verbatim}
lake build Green88
lake env lean --trust=0 ReplayProject.lean
\end{verbatim}
\par\end{samepage}
The replay imports the built external dependencies and rechecks the project declarations in a fresh kernel environment. It rechecked 1,831 declarations across 71 project modules and recovered all 31 target declarations. For the theorems in the table, \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\section*{AI disclosure}
Shuma Sato selected the problem, directed the investigation, and assembled the research materials. AI systems generated the mathematical arguments and the Lean formalization, and assisted with the computations, drafting, and revision of the manuscript.

\end{document}